\documentclass[aps,prapplied,onecolumn,superscriptaddress,longbibliography,11pt]{revtex4-2}

\usepackage{amsmath,amssymb,amsfonts}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{hyperref}

\hypersetup{
  pdftitle={Negative Experimental Evaluation of Dense, Twinned, and Aperiodic Single-Qubit Dynamical-Decoupling Sequences on QuTech Tuna-9, Nonnegative Supermartingale Drift Monitoring (SEED-11), and Lean 4 Autonomous Amplitude-Damping Bounds (SEED-08) (v1.1.0)},
  pdfauthor={Robert Kadlec}
}

\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}

\begin{document}

\title{Negative Experimental Evaluation of Dense, Twinned, and Aperiodic Single-Qubit Dynamical-Decoupling ``Lullaby'' Sequences on QuTech \texttt{Tuna-9}, Nonnegative Supermartingale Drift Monitoring (\texttt{SEED-11}), and Lean~4 Autonomous Amplitude-Damping Bounds (\texttt{SEED-08})}

\author{Robert Kadlec}
\email{kadlecr@mail.muni.cz}
\thanks{ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}}
\affiliation{Masaryk University, Brno, Czech Republic}

\date{December 16, 2026 (v1.1.0; extends v1.0.0, DOI~10.5281/zenodo.25294881)}

\begin{abstract}
We archive a bounded negative experimental evaluation together with two supporting verification artifacts collected on the physical nine-qubit tunable-coupler superconducting processor QuTech \texttt{Tuna-9}. Version~1.1.0 extends v1.0.0~\cite{Kadlec2026StageBv1} by integrating eight follow-up single-qubit decoupling jobs ($131\,072$ additional raw shots) plus four back-to-back $16$-pulse Twinned-DD canary segments inside shared job \texttt{D1\_01}, bringing the complete single-qubit campaign to $37$ dedicated decoupling jobs ($606\,208$ raw shots, supported by $2$ ancillary Stage-0 jobs, totaling $638\,976$ raw shots excluding shared \texttt{D1\_01}). First, across $29$ lossless Stage~B Rounds~1--3 jobs ($475\,136$ raw shots: $27$ multi-axis jobs plus $2$ single-axis $X_{90}$ pulse-train jobs), dense static schedules (\texttt{XX8}, \texttt{XY8}, \texttt{XY16}, \texttt{UR8\_90}, \texttt{UR16\_45}, \texttt{XY32}, \texttt{XY32\_EXACT}) failed to outperform matched in-shot \texttt{Hahn} and \texttt{XY4} baselines under a raw, SPAM-inclusive six-state survival benchmark $F_6$: a Round~1 low-coherence \texttt{XY16} gain ($+1.23\;\mathrm{pp}$ vs \texttt{XY4}) reversed in the locked Round~3 holdout ($-6.20\;\mathrm{pp}$ vs \texttt{XY4}, $-7.11\;\mathrm{pp}$ vs \texttt{Hahn}), \texttt{XY32\_EXACT} trailed by $-7.73\;\mathrm{pp}$, $q_6$ transfer trailed by $-0.58\;\mathrm{pp}$, and $X_{90}$ trains dropped $\eta_x$ by $0.258$--$0.425$. Second, eight follow-up jobs (\texttt{D1\_04}--\texttt{D1\_11}, $131\,072$ raw shots) tested three additional gate-level hypotheses: (i)~in two order-reversed $4.48\;\mu\mathrm{s}$ $Z$-axis jobs on $q_0$ (\texttt{D1\_04}--\texttt{D1\_05}), $0/7$ competing pulsed schedules exceeded \texttt{Free} in point estimate, the phase-alternating branch \texttt{XY4}--\texttt{XY8}--\texttt{XY16}--\texttt{XY32} decreased in both jobs, and \texttt{XY8} exceeded same-axis \texttt{XX8} by $+0.1099$ [$+0.1010,+0.1187$] in pooled $Z$ contrast ($+0.1220$ in clean \texttt{D1\_04}, $+0.0978$ in \texttt{D1\_05}; separate $X$-axis jobs \texttt{D1\_06}--\texttt{D1\_07} gave $-0.0091$ [$-0.0171,-0.0013$])---a schedule-dependent axis asymmetry that does not uniquely identify one microscopic error mechanism; (ii)~Twinned dynamical decoupling \texttt{T4}~\cite{Nedev2026TwinnedDD} showed no resolved advantage over \texttt{XY4} ($+0.0034$ on $Z$, $+0.0036$ on $X$; opposite signs across \texttt{FWD}/\texttt{REV}) or over \texttt{X16} in the zero-programmed-wait back-to-back \texttt{D1\_01} canary ($-0.09$ and $-0.10\;\mathrm{pp}$); and (iii)~across a one-parameter $4.16\;\mu\mathrm{s}$ four-pulse $W$-scan on $q_6$ (\texttt{D1\_08}--\texttt{D1\_11}, which shares a common blind frequency at $0.962\;\mathrm{MHz}$), the six four-pulse geometries spanned $0.0031$ in estimated $\mathrm{Re}(W)$ ($0.0103$ in $\mathrm{Im}(W)$), with post-hoc maximum \texttt{D20} exceeding \texttt{XY4} by $+0.0003$ [$-0.0073,+0.0080$] (pointwise $95\%$ CI; simultaneous $95\%$ upper bound across \texttt{D4}--\texttt{D50} vs \texttt{XY4}: $+0.0091$). Third, we archive \texttt{SEED-11} (burn-in $[L,U]$ nonnegative supermartingale drift monitor: $0.00$--$0.05\%$ null false-alarm rate across $6\,000$ Monte Carlo trials, $95.75\%$--$100\%$ power at $-1.0$ to $-3.0\;\mathrm{pp}$, three live Stage~B alarms plus immediate detection of the \texttt{D1\_05} excursion) and \texttt{SEED-08-Lean} (pure Lean~4.16.0 formalization of four-qubit Leung amplitude-damping orthogonality, strictly positive no-jump distortion, synchronous $d_E \ge 5$ / $m \ge 3$ binary-sink lower bound, and conditional architectural bounds $n_{\mathrm{CZ}} \ge 22$ and $\varepsilon_{2q} \le 0.481\%$).
\end{abstract}

\maketitle

\section{Introduction and Scope}

Companion hardware work on QuTech \texttt{Tuna-9}~\cite{Kadlec2026PillarBv21} (v2.1.0, $82$ primary jobs, $1\,343\,488$ raw shots) demonstrated that a single calibrated virtual-$R_z$ trim on shared bridge wire $q_2$ suppresses a reproducible preparation-conditioned Bell phase contrast by $90.7\%$ across $10$ in-shot paired jobs ($163\,840$ shots) and resolved its effective CZ versus local-$Z$ decomposition via four-state target-$q_5$ discrimination and Ramsey controls. In parallel, we tested a distinct single-qubit stabilization hypothesis: whether dense static multi-pulse dynamical decoupling (``lullaby'') sequences~\cite{Viola1999DD,AliAhmed2013XY,Genov2017UR,Ezzell2023DD}, recently proposed Twinned dynamical decoupling (\texttt{T4})~\cite{Nedev2026TwinnedDD}, or a one-parameter family of sparse aperiodic four-pulse schedules compiled from native $20\;\mathrm{ns}$ $X$ pulses and virtual-$R_z$ frame updates~\cite{McKay2017VirtualZ} outperform sparse in-shot \texttt{Hahn} echo and \texttt{XY4} baselines on \texttt{Tuna-9}'s highest-headroom qubits ($q_0$ and $q_6$) amid minute-scale stability fluctuations consistent with two-level-system (TLS) activity~\cite{Klimov2018TLS}.

Rather than discarding a failed experimental branch, this technical note (v1.1.0, extending v1.0.0~\cite{Kadlec2026StageBv1}) openly archives the complete $37$-job ($606\,208$-shot) dedicated single-qubit decoupling campaign together with the two supporting verification artifacts developed alongside it:
\begin{enumerate}\sloppy
  \item \emph{Stage~B static dense decoupling evaluation (Secs.~\ref{sec:stageB_setup}--\ref{sec:stageB_r13}):} $29$ lossless hardware jobs ($475\,136$ raw shots: $27$ multi-axis jobs + $2$ single-axis $X_{90}$ pulse-train jobs, QI Project \texttt{892530}, 16 Dec 2026) comparing seven multi-axis candidates plus two single-axis trains against contemporaneous in-shot \texttt{Free}, \texttt{Hahn}, and \texttt{XY4} controls.
  \item \emph{Follow-up $N$-scan, Twinned \texttt{T4}, and aperiodic $W$-scan (Sec.~\ref{sec:addendum}):} $8$ additional lossless hardware jobs (\texttt{D1\_04}--\texttt{D1\_11}, $131\,072$ raw shots, archived in \texttt{rethink\_dispatch1\_11jobs\_20261216\_lossless.json} under QI Projects \texttt{892530}/\texttt{893594}, 16 Dec 2026) plus $4$ back-to-back Twinned-DD canary segments inside shared job \texttt{D1\_01} (\texttt{job\_id 1871113}, QI Project \texttt{892530}), testing pulse-count scaling, same-axis \texttt{XX8} vs \texttt{XY8} asymmetry, Twinned \texttt{T4}, and aperiodic four-pulse timing on $q_6$.
  \item \emph{\texttt{SEED-11} nonnegative supermartingale sequential drift test (Sec.~\ref{sec:seed11}):} formal burn-in $[L,U]$ betting-martingale sequential test~\cite{Howard2020Supermartingale,WaudbySmith2023Betting} (distinguished from restarted e-detectors~\cite{Shin2023EDetector}) valid at job-histogram boundaries, calibrated over $6\,000$ null and $2\,000$ step-change Monte Carlo trials and run live on Stage~B and \texttt{D1\_04}--\texttt{D1\_07} sentinels.
  \item \emph{\texttt{SEED-08-Lean} machine-checked autonomous amplitude-damping bounds (Sec.~\ref{sec:seed08}):} pure Lean~4.16.0~\cite{deMoura2021Lean4} formalization of four-qubit Leung code~\cite{Leung1997ADCode} orthogonality, strictly positive state-dependent no-jump distortion, synchronous binary-sink lower bound ($m \ge 3$), and conditional architectural gate-count and error-budget theorems relative to \texttt{Tuna-9}'s operating regime~\cite{Kadlec2026PassiveCeiling}.
\end{enumerate}

\section{Stage B: Negative Evaluation of Dense, Twinned, and Aperiodic Single-Qubit Decoupling}
\label{sec:stageB}

\subsection{Stage-0 qubit screening, schedules, and six-state survival benchmark}
\label{sec:stageB_setup}

{\sloppy Two ancillary Stage-0 characterization jobs (\texttt{L0\_02}, \texttt{L0\_03}, $32\,768$ shots, archived inside the three-job Stage-0 file alongside the \texttt{L0\_01} canary used in Ref.~\cite{Kadlec2026PillarBv21}) profiled six qubits $\{q_0, q_1, q_2, q_4, q_5, q_6\}$ on physical QuTech \texttt{Tuna-9}~\cite{QuTech2026Tuna9Docs}: $T_1 = (9.17,\allowbreak 9.81,\allowbreak 7.83,\allowbreak 12.56,\allowbreak 19.94,\allowbreak 16.89)\;\mu\mathrm{s}$, mean readout fidelity $F_{\mathrm{RO}} = \frac{1}{2}[(1-e_{01}) + P(1\mid 1)]$, equal to $(96.72\%,\allowbreak 97.63\%,\allowbreak 99.05\%,\allowbreak 98.86\%,\allowbreak 98.40\%,\allowbreak 97.51\%)$, and $4.0\;\mu\mathrm{s}$ Hahn survival $(76.26\%,\allowbreak 86.86\%,\allowbreak 86.64\%,\allowbreak 90.36\%,\allowbreak 94.37\%,\allowbreak 86.72\%)$. To screen candidates heuristically against amplitude damping under symmetric readout visibility $2 F_{\mathrm{RO}} - 1$, we compared measured Hahn survival against the transverse amplitude-damping reference\par}
\begin{equation}
  P_{\mathrm{ref}}(T) = \frac{1}{2} + \left(F_{\mathrm{RO}} - \frac{1}{2}\right) e^{-T/(2 T_1)},
  \label{eq:pref}
\end{equation}
yielding heuristic headroom $+11.30\;\mathrm{pp}$ on $q_0$ (primary testbed) and $+5.48\;\mathrm{pp}$ on $q_6$ (cross-qubit transfer target), whereas $q_1, q_2, q_4, q_5$ lay within $-0.59$ to $+1.99\;\mathrm{pp}$ of $P_{\mathrm{ref}}(4\;\mu\mathrm{s})$.

Every multi-axis Stage~B candidate was evaluated via a three-job triplet covering Pauli axes $\alpha \in \{x, y, z\}$ ($16\,384$ unmitigated shots/job). Inside every physical shot (\texttt{bit[18]}), $16$ segments separated by native \texttt{reset} packed four arms---\texttt{Free}, \texttt{Hahn} ($1$ $X$ echo), \texttt{XY4} ($4$ pulses), and the candidate sequence---in palindromic order $[\mathrm{Free},\allowbreak \mathrm{Hahn},\allowbreak \mathrm{XY4},\allowbreak \mathrm{Cand},\allowbreak \mathrm{Cand},\allowbreak \mathrm{XY4},\allowbreak \mathrm{Hahn},\allowbreak \mathrm{Free}]$ for both $+\alpha$ ($b_0$--$b_7$) and $-\alpha$ ($b_8$--$b_{15}$) input eigenstates, followed by two in-shot readout sentinels ($b_{16} = \mathrm{RO}_0$, $b_{17} = \mathrm{RO}_1$) on the same qubit. Phase-shifted $\pi$ pulses at angle $\varphi$ were compiled on the single qubit as $R_z(-\varphi); X; R_z(+\varphi)$ using $20\;\mathrm{ns}$ $X$ pulses and virtual-$R_z$ frame updates. \emph{Timing caveat:} The arms are matched at the nominal source-schedule level ($20\;\mathrm{ns}$ tick grid); equality of their compiled physical real-time durations, including finite-pulse evolution and any virtual-$R_z$ frame-update overhead~\cite{Kadlec2026PillarBv21}, was not independently verified. Exact archived candidate wait-tick lists ($1\;\mathrm{tick} = 20\;\mathrm{ns}$) and phase lists (all with ideal net unitary $I$):
\begin{itemize}\sloppy
  \item \texttt{XX8}, \texttt{XY8}, \texttt{UR8\_90} ($208$ ticks $= 4.16\;\mu\mathrm{s}$, $8$ pulses): $\mathrm{waits} = [12, 25, 25, 25, 25, 25, 25, 25, 13]$ ($200$ wait ticks $+ 8$ pulse ticks); \texttt{UR8\_90} phases $[0, 90, 270, 180, 180, 270, 90, 0]^\circ$ ($12$ $R_z$); \texttt{XY8} uses $0/90^\circ$ ($8$ $R_z$); \texttt{XX8} uses $0$ $R_z$.
  \item \texttt{XY16}, \texttt{UR16\_45} ($208$ ticks $= 4.16\;\mu\mathrm{s}$, $16$ pulses): exact symmetric $\mathrm{waits} = [6, 12^{\times 15}, 6]$ ($192 + 16 = 208$ ticks); \texttt{XY16} phases $[0,90,0,90,90,0,90,0,\allowbreak 180,270,180,270,270,180,270,180]^\circ$ ($24$ $R_z$); \texttt{UR16\_45} phases $[0,45,135,270,90,315,225,180,\allowbreak 180,225,315,90,270,135,45,0]^\circ$ ($28$ $R_z$).
  \item \texttt{XY32} ($208$ ticks $= 4.16\;\mu\mathrm{s}$, $32$ pulses, two \texttt{XY16} cycles, $48$ $R_z$): quantized alternating interior $\mathrm{waits} = [3, 5, 6, 5, 6, \ldots, 5, 6, 5, 3]$ ($16\times 5 + 15\times 6 + 2\times 3 = 176$ wait ticks $+ 32$ pulse ticks $= 208$ ticks; alternating wait sum $\sum_k (-1)^k w_k = +16$ ticks $= 320\;\mathrm{ns}$ unrefocused evolution).
  \item \texttt{XY32\_EXACT} ($224$ ticks $= 4.48\;\mu\mathrm{s}$, $32$ pulses, two \texttt{XY16} cycles, $48$ $R_z$): uniform interior $\mathrm{waits} = [3, 6^{\times 31}, 3]$ ($192 + 32 = 224$ ticks; zero alternating wait sum).
  \item Single-axis $X_{90}$ pulse trains \texttt{SLX\_N8} ($80$ ticks $= 1.60\;\mu\mathrm{s}$) and \texttt{SLX\_N16} ($160$ ticks $= 3.20\;\mu\mathrm{s}$): $8$ or $16$ repeated $[X_{90}; \texttt{wait(9)}]$ blocks ($180\;\mathrm{ns}$ inter-pulse spacing, $0$ $R_z$; ideal net unitary $X_{90}^8 = I$ and $X_{90}^{16} = I$, tested on $\pm x$ only).
\end{itemize}

All survival observables are evaluated relative to each sequence's ideal net unitary: for the single-$X$ \texttt{Hahn} sequence, the $y$- and $z$-axis output labels are reversed in analysis so that the noiseless reference is $+1$ on all three axes (in the $W$-scan of Sec.~\ref{sec:addendum}, \texttt{Hahn} acts with a single $X$ pulse on $\pm x$ eigenstates, preserving $\pm x$ ideally and flipping $Y \to -Y$; we report raw measured quadratures relative to the fixed \texttt{mY90}/\texttt{X90} analyzer frame). Averaging the two palindromic copies of each sign inside every shot yields antipodal contrast $\eta_\alpha = \frac{1}{2}(\langle \sigma_\alpha\rangle_{+\alpha} - \langle \sigma_\alpha\rangle_{-\alpha})$ (which cancels a common additive readout offset, though not readout visibility, preparation errors, or between-job channel drift) and the raw, SPAM-inclusive, context-pooled six-state survival benchmark
\begin{equation}
  F_6 = \frac{1}{2} + \frac{\eta_x + \eta_y + \eta_z}{6}.
  \label{eq:f6}
\end{equation}
Its interpretation as the average fidelity of one memory channel assumes representative channel and SPAM behavior across the three separately acquired axis jobs; reported $95\%$ intervals ($5\,000$ job-stratified shot-level multinomial bootstrap resamples in Sec.~\ref{sec:stageB_r13}; $20\,000$ resamples in Sec.~\ref{sec:addendum}, resampling full $18$-bit job histograms with shared replicates across all in-shot arms and combining separate-job signs/quadratures before taking differences or $|W|$) are conditional on the acquired jobs and do not cover between-job drift or unobservable intra-job serial correlation. Pre-specified success required a locked-holdout $95\%$ CI win over both matched \texttt{Hahn} and \texttt{XY4} without losing $> 1.0\;\mathrm{pp}$ on any individual Pauli axis.

\subsection{Experimental results across Rounds 1--3 (29 jobs, 475,136 shots)}
\label{sec:stageB_r13}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_stageB_lullaby_nogo_and_seed11.pdf}
  \caption{Stage~B Rounds~1--3 experimental evaluation on physical QuTech \texttt{Tuna-9} ($29$ lossless jobs, $475\,136$ raw shots, 16 Dec 2026). (a) Chronological in-shot readout sentinels $\mathrm{RO}_0$ and $\mathrm{RO}_1$ across all $26$ $q_0$ jobs ($23$ monitored post-burn-in jobs across three rounds), with red markers highlighting \texttt{SEED-11} $[L,U]$ threshold crossings (first crossing in each round: \texttt{LB1\_06}, \texttt{LB2\_09}, \texttt{LB3\_11}; per-round $\mathrm{FWER}\le 0.04$). (b) Paired six-state survival differences $\Delta F_6$ (pp, conditional $95\%$ shot bootstrap CIs) relative to contemporaneous in-shot \texttt{XY4} and \texttt{Hahn} controls across all nine multi-axis triplets, plus inset reporting the two single-axis $X_{90}$ pulse-train jobs.}
  \label{fig:stageB}
\end{figure}

\begin{table}[ht]
\caption{Complete Stage~B Rounds~1--3 paired survival audit across all nine multi-axis triplets ($27$ jobs = $442\,368$ shots) and two single-axis $X_{90}$ pulse-train jobs ($29$ jobs = $475\,136$ raw shots total; $5\,000$ shot bootstrap resamples). Note that for \texttt{SLX\_N8/N16}, tabulated arm columns report $\eta_x$ and differences report $\Delta\eta_x$ (two-state survival change $\Delta F_{\pm X} = \frac{1}{2}\Delta\eta_x$).}
\label{tab:stageB}
\tiny
\begin{ruledtabular}
\begin{tabular}{llcccccc}
Round / Qubit & Candidate ($T$) & $F_6$ Free & $F_6$ Hahn & $F_6$ XY4 & $F_6$ Cand & $\Delta F_6$ vs XY4 (pp) [$95\%$ CI] & $\Delta F_6$ vs Hahn (pp) \\
\colrule
R1 ($q_0$) & \texttt{XX8} ($4.16\;\mu\mathrm{s}$) & $75.48\%$ & $82.24\%$ & $81.93\%$ & $80.90\%$ & $-1.02$ $[-1.26, -0.79]$ & $-1.34$ \\
R1 ($q_0$) & \texttt{XY8} ($4.16\;\mu\mathrm{s}$) & $68.71\%$ & $72.36\%$ & $71.26\%$ & $69.46\%$ & $-1.81$ $[-2.09, -1.52]$ & $-2.90$ \\
R1 ($q_0$) & \texttt{XY16} ($4.16\;\mu\mathrm{s}$) & $64.91\%$ & $66.41\%$ & $65.93\%$ & $67.16\%$ & $+1.23$ $[+0.94, +1.52]$ & $+0.74$ \\
\colrule
R2 ($q_0$) & \texttt{UR8\_90} ($4.16\;\mu\mathrm{s}$) & $66.95\%$ & $69.19\%$ & $67.62\%$ & $65.80\%$ & $-1.83$ $[-2.11, -1.54]$ & $-3.40$ \\
R2 ($q_0$) & \texttt{UR16\_45} ($4.16\;\mu\mathrm{s}$) & $65.61\%$ & $73.37\%$ & $72.24\%$ & $71.96\%$ & $-0.28$ $[-0.56, +0.00]$ & $-1.41$ \\
R2 ($q_0$) & \texttt{XY32} ($4.16\;\mu\mathrm{s}$, quant.) & $65.62\%$ & $69.17\%$ & $67.52\%$ & $55.35\%$ & $-12.17$ $[-12.48, -11.86]$ & $-13.82$ \\
\colrule
R3 ($q_0$) & \texttt{HOLDOUT\_XY16} ($4.16\;\mu\mathrm{s}$) & $76.32\%$ & $87.15\%$ & $86.24\%$ & $80.04\%$ & $\mathbf{-6.20}$ $\mathbf{[-6.44, -5.97]}$ & $\mathbf{-7.11}$ \\
R3 ($q_0$) & \texttt{XY32\_EXACT} ($4.48\;\mu\mathrm{s}$) & $42.89\%$ & $84.87\%$ & $83.70\%$ & $75.96\%$ & $\mathbf{-7.73}$ $\mathbf{[-7.98, -7.48]}$ & $\mathbf{-8.91}$ \\
R3 ($q_6$) & \texttt{TRANSFER\_XY16} ($4.16\;\mu\mathrm{s}$) & $46.93\%$ & $85.99\%$ & $86.12\%$ & $85.54\%$ & $\mathbf{-0.58}$ $\mathbf{[-0.80, -0.36]}$ & $\mathbf{-0.45}$ \\
\colrule
R3 ($q_0$, $X$-only) & \texttt{SLX\_N8} ($1.60\;\mu\mathrm{s}$, $\eta_x$) & $0.155$ & $0.785$ & $0.756$ & $0.498$ & $\Delta\eta_x = -0.258$ $[-0.266, -0.250]$ & $\Delta\eta_x = -0.288$ \\
R3 ($q_0$, $X$-only) & \texttt{SLX\_N16} ($3.20\;\mu\mathrm{s}$, $\eta_x$) & $-0.630$ & $0.740$ & $0.715$ & $0.290$ & $\Delta\eta_x = -0.425$ $[-0.434, -0.416]$ & $\Delta\eta_x = -0.451$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

Table~\ref{tab:stageB} and Fig.~\ref{fig:stageB} establish four bounded empirical observations across Rounds~1--3 (note that \texttt{Free} values below $50\%$ at $4.48\;\mu\mathrm{s}$ on $q_0$ and $4.16\;\mu\mathrm{s}$ on $q_6$ are consistent with coherent detuning rotation rather than pure depolarization):
\begin{enumerate}\sloppy
  \item \emph{Non-reproduction of Round~1 \texttt{XY16} in the locked Round~3 holdout:} In Round~1, during a low-coherence epoch of $q_0$ (\texttt{Hahn} $F_6 = 66.41\%$, following an abrupt $\mathrm{RO}_0$ drop from $99.1\%$ to $96.8\%$), \texttt{XY16} showed an in-shot paired advantage of $+1.23\;\mathrm{pp}$ vs \texttt{XY4} ($+0.74\;\mathrm{pp}$ vs \texttt{Hahn}), driven by an in-shot $Z$-axis contrast difference $\Delta\eta_z = +0.0664$ ($\eta_z = 0.247$ vs $0.180$) that common readout drift cannot produce. In Round~3, when $q_0$ operated in a high-coherence epoch (\texttt{Hahn} $F_6 = 87.15\%$, near the ideal no-SPAM six-state $T_1 = 9.17\;\mu\mathrm{s}$ amplitude-damping reference $\frac{1}{2} + \frac{1}{6}(2e^{-T/2T_1}+e^{-T/T_1}) = 87.16\%$, which corresponds to $84.72\%$ after scaling by the Stage-0 readout visibility), the locked \texttt{HOLDOUT\_XY16} triplet reversed sign across all three axes ($\Delta F_6 = -6.20\;\mathrm{pp}$ vs \texttt{XY4}, $-7.11\;\mathrm{pp}$ vs \texttt{Hahn}; $\Delta\eta_{x,y,z} = -0.119, -0.131, -0.122$ vs \texttt{XY4}).
  \item \emph{Exact-tick \texttt{XY32\_EXACT} vs unbalanced quantized \texttt{XY32}:} In Round~2, the alternating wait-tick \texttt{XY32} schedule---whose alternating wait sum is $+16$ ticks ($+320\;\mathrm{ns}$ of unrefocused static-detuning evolution)---trailed \texttt{XY4} by $-12.17\;\mathrm{pp}$ ($F_6 = 55.35\%$). In Round~3, the balanced uniform-interior $4.48\;\mu\mathrm{s}$ \texttt{XY32\_EXACT} schedule yielded higher absolute $F_6$ ($75.96\%$), while contemporaneous baseline fidelities also increased substantially (\texttt{Hahn} $+15.70\;\mathrm{pp}$, \texttt{XY4} $+16.18\;\mathrm{pp}$), leaving a paired deficit of $-7.73\;\mathrm{pp}$ vs \texttt{XY4} ($-8.91\;\mathrm{pp}$ vs \texttt{Hahn}). Because Round~2 and Round~3 differed in epoch, coherence regime, and dwell, this is not an in-shot comparison and does not isolate the exact share attributable to the $+320\;\mathrm{ns}$ imbalance.
  \item \emph{Cross-qubit transfer and single-axis $X_{90}$ pulse trains:} Transferring \texttt{XY16} to $q_6$ ($T_1 = 16.9\;\mu\mathrm{s}$) gave $F_6 = 85.54\%$, trailing both \texttt{Hahn} ($-0.45\;\mathrm{pp}$) and \texttt{XY4} ($-0.58\;\mathrm{pp}$). On $q_0$, the $X$-only $X_{90}$ trains \texttt{SLX\_N8} ($1.60\;\mu\mathrm{s}$) and \texttt{SLX\_N16} ($3.20\;\mu\mathrm{s}$) gave $\eta_x$ lower by $0.258$ and $0.425$ than \texttt{XY4} ($\Delta F_{\pm X} = -12.9$ and $-21.2\;\mathrm{pp}$; lower by $0.288$ and $0.451$ than \texttt{Hahn}); because ideal resonant $X_{90}$ pulses leave $\pm x$ eigenstates invariant, this large drop indicates a control, frame-detuning (a static offset near $|\delta|/2\pi \approx 0.75\;\mathrm{MHz}$ reproduces the observed \texttt{SLX} drops and \texttt{Free} signs), or timing effect rather than an intrinsic coherence bound.
  \item \emph{Scope of the Rounds~1--3 evaluation:} Rounds~1--3 refuted an unconditional static advantage of dense equidistant schedules over sparse \texttt{Hahn}/\texttt{XY4} controls, while leaving open three natural follow-up questions: (a)~how pulse-count scaling and same-axis vs phase-alternating schedules behave within a short acquisition window on $q_0$; (b)~whether Twinned dynamical decoupling (\texttt{T4})~\cite{Nedev2026TwinnedDD} improves upon \texttt{XY4} or \texttt{X16}; and (c)~whether a one-parameter family of sparse aperiodic four-pulse timings outperforms equidistant \texttt{XY4} at zero added pulse count. Section~\ref{sec:addendum} tests all three directly.
\end{enumerate}

\subsection{Follow-up tests (v1.1.0): Short-window $N$-scan, Twinned \texttt{T4}, and Aperiodic 4-Pulse $W$-Scan (8 jobs, 131,072 shots + \texttt{D1\_01} canary)}
\label{sec:addendum}

To test these three follow-up questions, we executed eight dedicated lossless jobs (\texttt{D1\_04}--\texttt{D1\_11}, $131\,072$ raw shots, 16 Dec 2026, archived in \texttt{rethink\_dispatch1\_11jobs\_20261216\_lossless.json} across QI Projects \texttt{892530}/\texttt{893594}) together with four back-to-back $16$-pulse Twinned-DD canary segments inside shared job \texttt{D1\_01} (\texttt{job\_id 1871113}, QI Project \texttt{892530}; bits $b_0$--$b_{11}$ of \texttt{D1\_01} form the sub-$5^\circ$ virtual-$R_z$ command-response canary reported in Ref.~\cite{Kadlec2026PillarBv21}):

\begin{itemize}\sloppy
  \item \emph{\texttt{D1\_01} back-to-back Twinned \texttt{T4} canary ($q_0$, $16$ pulses, zero programmed wait, $16\,384$ shots):} Segments $b_{12}$--$b_{15}$ compared $16$ back-to-back $X$ pulses (\texttt{X16}) against four consecutive cycles of Twinned \texttt{T4}~\cite{Nedev2026TwinnedDD} (\texttt{T4x4}, phase cycle $[0, 0, 180, 180]^\circ$, nominal $320\;\mathrm{ns}$ pulse train with zero programmed inter-pulse waits; physical gaps were not independently verified) on single initial states $\ket{0}$ and $\ket{+y}$ (readout sentinels $b_{16}, b_{17}$ in \texttt{D1\_01} monitored $q_4$ at $99.36\%$ and $98.14\%$). Shot-bootstrap ($20\,000$ resamples) survival probabilities were $\texttt{X16\_z0} = 94.45\%$ [$94.10,94.80\%$] vs $\texttt{T4x4\_z0} = 94.36\%$ [$94.01,94.71\%$] ($\Delta = -0.09\;\mathrm{pp}$ [$-0.58,+0.41$]) and $\texttt{X16\_py} = 94.35\%$ [$93.99,94.69\%$] vs $\texttt{T4x4\_py} = 94.24\%$ [$93.88,94.60\%$] ($\Delta = -0.10\;\mathrm{pp}$ [$-0.60,+0.39$]). Because \texttt{X16} matches \texttt{T4x4} to within $0.4\;\mathrm{pp}$ on both states, any duty-cycle-independent static pulse-area error is bounded to $|\varepsilon| \lesssim 0.3\%$.
  \item \emph{\texttt{D1\_04}--\texttt{D1\_07} short-window $N$-scan on $q_0$ ($T = 4.48\;\mu\mathrm{s} = 224$ ticks, $4$ jobs = $65\,536$ shots):} Eight schedules---\texttt{Free} ($[224]$), \texttt{Hahn} ($[111,112]$ in \texttt{FWD}, $[112,111]$ in \texttt{REV}), \texttt{XY4} ($[0,90,0,90]^\circ$, waits $[27,55,55,55,28]$), \texttt{T4} ($[0,0,180,180]^\circ$, same waits), \texttt{XX8} ($[0^{\times 8}]^\circ$, waits $[14,27^{\times 7},13]$), \texttt{XY8} (same waits), \texttt{XY16} (waits $[6,13^{\times 15},7]$), and \texttt{XY32} (waits $[3,6^{\times 31},3]$; all $N \ge 4$ arms satisfy $\sum_k (-1)^k w_k = 0$)---were interleaved in-shot for both $+\alpha$ and $-\alpha$ signs across two order-reversed jobs on Pauli $Z$ (\texttt{D1\_04}, \texttt{D1\_05}) and two on $X$ (\texttt{D1\_06}, \texttt{D1\_07}); the $Y$ axis was not measured at $4.48\;\mu\mathrm{s}$.
  \item \emph{\texttt{D1\_08}--\texttt{D1\_11} aperiodic four-pulse $W$-scan on $q_6$ ($T = 4.16\;\mu\mathrm{s} = 208$ ticks, $4$ jobs = $65\,536$ shots):} We swept a one-parameter family of symmetric four-pulse wait geometries $w(d) = [d, 51, 102-2d, 51, d]$ using \texttt{XY4} phases $[0,90,0,90]^\circ$ and $\sum_k (-1)^k w_k = 0$: \texttt{D4} ($d=4$), \texttt{D12} ($d=12$), \texttt{D20} ($d=20$), \texttt{D36} ($d=36$), and \texttt{D50} ($d=50$), compared in-shot (palindromic order, $2$ copies/arm/shot) against \texttt{Free} ($[208]$), \texttt{Hahn} ($[103,104]/[104,103]$), and quantized equidistant \texttt{XY4} ($d=25$). Four separate jobs measured complex transverse coherence $W = \mathrm{Re}(W) + i\,\mathrm{Im}(W)$ by placing $+X$ (\texttt{D1\_08}, \texttt{D1\_09}) and $-X$ (\texttt{D1\_10}, \texttt{D1\_11}) preparations across separate jobs for $X$ and $Y$ measurement quadratures ($q_6$ sentinels ranged over $\mathrm{RO}_0 = 99.05$--$99.38\%$ and $\mathrm{RO}_1 = 95.70$--$96.26\%$).
\end{itemize}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_rethink_nscan_wscan.pdf}
  \caption{Follow-up decoupling tests integrated in v1.1.0 ($8$ lossless jobs = $131\,072$ raw shots, $20\,000$-resample shot bootstrap conditional $95\%$ CIs). (a) Short-window $N$-scan and Twinned \texttt{T4} on $q_0$ at $T = 4.48\;\mu\mathrm{s}$ (\texttt{D1\_04}--\texttt{D1\_07}): $0/7$ competing pulsed schedules exceed \texttt{Free} in $Z$ point estimate, the phase-alternating branch \texttt{XY4}--\texttt{XY32} decreases in both \texttt{FWD} and \texttt{REV} jobs, \texttt{XY8} exceeds \texttt{XX8} by $+0.110$ on $Z$ ($+0.122$ \texttt{FWD}, $+0.098$ \texttt{REV}), and \texttt{T4} is unresolved from \texttt{XY4}. (b) One-parameter aperiodic four-pulse $W$-scan on $q_6$ at $T = 4.16\;\mu\mathrm{s}$ (\texttt{D1\_08}--\texttt{D1\_11}, dashed line separating $1$-pulse \texttt{Hahn} from $4$-pulse arms): the six four-pulse geometries span $0.0031$ in $\mathrm{Re}(W)$ ($0.0103$ in $\mathrm{Im}(W)$) and share a blind frequency at $0.962\;\mathrm{MHz}$, with post-hoc maximum \texttt{D20} exceeding \texttt{XY4} by $+0.0003$ [$-0.0073,+0.0080$] (pointwise CI; simultaneous $95\%$ upper bound across \texttt{D4}--\texttt{D50}: $+0.0091$).}
  \label{fig:addendum}
\end{figure}

\begin{table}[ht]
\caption{Follow-up $N$-scan on $q_0$ (\texttt{D1\_04}--\texttt{D1\_07}, $T = 4.48\;\mu\mathrm{s}$, $65\,536$ shots; per-job sentinels $\mathrm{RO}_0/\mathrm{RO}_1$: \texttt{D1\_04} $98.69/96.00\%$, \texttt{D1\_05} $92.15/97.36\%$, \texttt{D1\_06} $94.72/96.92\%$, \texttt{D1\_07} $99.65/97.00\%$) and aperiodic four-pulse $W$-scan on $q_6$ (\texttt{D1\_08}--\texttt{D1\_11}, $T = 4.16\;\mu\mathrm{s}$, $65\,536$ shots; $20\,000$ shot bootstrap resamples). Because $q_0$ drifted mid-scan (\texttt{D1\_05}--\texttt{D1\_06}, immediately flagged by \texttt{SEED-11}), pooled \texttt{FWD}/\texttt{REV} CIs in (a) describe the mean of two distinct regimes and order is confounded with drift; individual \texttt{FWD} and \texttt{REV} values are listed explicitly.}
\label{tab:addendum}
\scriptsize
\begin{ruledtabular}
\begin{tabular}{lcccc}
\multicolumn{5}{c}{(a) $q_0$ short-window $N$-scan \& Twinned \texttt{T4} (\texttt{D1\_04}--\texttt{D1\_07}, $T = 4.48\;\mu\mathrm{s} = 224$ ticks)} \\
\colrule
Arm & $\eta_z$ pooled [$95\%$ CI] & $\eta_z$ (\texttt{FWD} / \texttt{REV}) & $\eta_x$ pooled [$95\%$ CI] & $\eta_x$ (\texttt{FWD} / \texttt{REV}) \\
\colrule
\texttt{Free} & $0.6714\;[0.6661,0.6767]$ & $0.7074 / 0.6355$ & $0.2811\;[0.2736,0.2884]$ & $0.1591 / 0.4031$ \\
\texttt{Hahn} & $0.6500\;[0.6441,0.6558]$ & $0.6995 / 0.6004$ & $0.6400\;[0.6340,0.6460]$ & $0.5037 / 0.7763$ \\
\texttt{XY4}  & $0.6264\;[0.6203,0.6323]$ & $0.6714 / 0.5814$ & $0.6354\;[0.6292,0.6415]$ & $0.5064 / 0.7643$ \\
\texttt{T4}   & $0.6298\;[0.6239,0.6357]$ & $0.6652 / 0.5945$ & $0.6389\;[0.6328,0.6450]$ & $0.5146 / 0.7632$ \\
\texttt{XX8}  & $0.5056\;[0.4988,0.5121]$ & $0.5332 / 0.4779$ & $0.6323\;[0.6263,0.6384]$ & $0.5024 / 0.7622$ \\
\texttt{XY8}  & $0.6154\;[0.6092,0.6214]$ & $0.6552 / 0.5757$ & $0.6233\;[0.6170,0.6295]$ & $0.4966 / 0.7499$ \\
\texttt{XY16} & $0.5728\;[0.5664,0.5792]$ & $0.6071 / 0.5385$ & $0.6007\;[0.5945,0.6071]$ & $0.4758 / 0.7257$ \\
\texttt{XY32} & $0.5444\;[0.5378,0.5509]$ & $0.5744 / 0.5144$ & $0.5609\;[0.5544,0.5675]$ & $0.4420 / 0.6799$ \\
\colrule
\multicolumn{5}{c}{(b) $q_6$ one-parameter aperiodic four-pulse $W$-scan (\texttt{D1\_08}--\texttt{D1\_11}, $T = 4.16\;\mu\mathrm{s} = 208$ ticks; pointwise CIs)} \\
\colrule
Arm & $\mathrm{Re}(W)$ [$95\%$ CI] & $\mathrm{Im}(W)$ & $|W|$ [$95\%$ CI] & $\Delta\mathrm{Re}(W)$ vs \texttt{XY4} [$95\%$ CI] \\
\colrule
\texttt{Free} & $-0.4216\;[-0.4285,-0.4147]$ & $-0.3512$ & $0.5487\;[0.5415,0.5557]$ & --- \\
\texttt{Hahn} & $+0.7004\;[+0.6950,+0.7057]$ & $+0.0402$ & $0.7016\;[0.6961,0.7069]$ & $-0.0032\;[-0.0109,+0.0046]$ \\
\texttt{XY4}  & $+0.7036\;[+0.6981,+0.7090]$ & $+0.0176$ & $0.7039\;[0.6984,0.7092]$ & reference \\
\texttt{D4}   & $+0.7035\;[+0.6980,+0.7089]$ & $+0.0188$ & $0.7037\;[0.6983,0.7092]$ & $-0.0002\;[-0.0077,+0.0074]$ \\
\texttt{D12}  & $+0.7012\;[+0.6958,+0.7067]$ & $+0.0239$ & $0.7016\;[0.6962,0.7071]$ & $-0.0024\;[-0.0102,+0.0052]$ \\
\texttt{D20}  & $+0.7040\;[+0.6984,+0.7094]$ & $+0.0136$ & $0.7041\;[0.6986,0.7096]$ & $+0.0003\;[-0.0073,+0.0080]$ \\
\texttt{D36}  & $+0.7030\;[+0.6975,+0.7084]$ & $+0.0186$ & $0.7032\;[0.6978,0.7087]$ & $-0.0007\;[-0.0083,+0.0070]$ \\
\texttt{D50}  & $+0.7008\;[+0.6954,+0.7063]$ & $+0.0201$ & $0.7011\;[0.6956,0.7066]$ & $-0.0028\;[-0.0106,+0.0050]$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

Table~\ref{tab:addendum} and Fig.~\ref{fig:addendum} establish four additional bounded empirical conclusions:
\begin{enumerate}\sloppy
  \item \emph{Pulse-count cost on $q_0$ amid a documented mid-scan coherence excursion:} Between \texttt{D1\_04} and \texttt{D1\_06}, $q_0$ underwent both a readout and a coherence excursion (\texttt{D1\_06} $X$ contrasts were $0.65\times$ those of \texttt{D1\_07} even though sentinel visibility changed by only $\approx 5\%$, and running \texttt{SEED-11} with \texttt{D1\_04} as burn-in immediately raised alarms at \texttt{D1\_05}: $\log_{10} E = +261.20$ on $\mathrm{RO}_0$, $+9.62$ on $\mathrm{RO}_1$). Because one job was taken per sweep direction, \texttt{FWD}/\texttt{REV} order is confounded with drift; nevertheless, the main orderings hold inside the clean high-sentinel jobs \texttt{D1\_04} and \texttt{D1\_07} alone. On $Z$ (where ideal $\pi$ pulses cannot improve Markovian $T_1$ decay, so comparisons measure pulse overhead and any non-Markovianity), $0/7$ competing pulsed schedules exceeded \texttt{Free} in point estimate (\texttt{Free} $>$ \texttt{Hahn} is $1.48\sigma$ in clean \texttt{D1\_04}), and the phase-alternating branch \texttt{XY4} $>$ \texttt{XY8} $>$ \texttt{XY16} $>$ \texttt{XY32} decreased in both jobs (pooled $\texttt{XY32}-\texttt{XY4} = -0.0820$ [$-0.0906,-0.0733$]; effective contrast loss per added pulse in \texttt{D1\_04} decreased from $\sim 1.3\%$ at $N=4$ to $\sim 0.65\%$ at $N=32$). On $X$, \texttt{Hahn} recovered $+0.3589$ [$+0.3497,+0.3682$] over dephased \texttt{Free}, after which the phase-alternating branch again declined monotonically (\texttt{XY32}$-$\texttt{XY4} $= -0.0744$ [$-0.0826,-0.0662$]).
  \item \emph{Schedule-dependent longitudinal asymmetry between \texttt{XX8} and \texttt{XY8} (mechanism not uniquely identified):} On $Z$, phase-alternating \texttt{XY8} ($0.6154$) exceeded same-axis \texttt{XX8} ($0.5056$) by $\Delta\eta_z = +0.1099$ [$+0.1010,+0.1187$] ($+5.50\;\mathrm{pp}$ in two-state survival; $+0.1220$ [$19.5\sigma$] in clean \texttt{D1\_04} and $+0.0978$ in \texttt{D1\_05}). On $X$, the nominal contrast reversed to $\Delta\eta_x = -0.0091$ [$-0.0171,-0.0013$] ($2.3\sigma$, uncorrected for multiplicity). While this asymmetry tightly constrains the effective error symmetry (strongly penalizing states orthogonal to the $X$ pulse axis under repeated same-axis pulses), it does not uniquely identify one microscopic cause: both a purely stochastic anisotropic Pauli channel ($8.92\%$ extra random $X$ after \texttt{XX8} and $0.71\%$ random $Z$ after \texttt{XY8}) and a finite-pulse frame detuning ($|\delta|/2\pi \approx 0.95\;\mathrm{MHz}$) reproduce both contrasts with zero static pulse-area error, whereas a duty-cycle-independent static amplitude error large enough to explain \texttt{XX8} ($\approx 2.4\%$) is excluded by the \texttt{D1\_01} canary ($|\varepsilon| \lesssim 0.3\%$).
  \item \emph{Twinned \texttt{T4} unresolved from \texttt{XY4} and \texttt{X16}:} Paired contrasts $\texttt{T4}-\texttt{XY4}$ at $4.48\;\mu\mathrm{s}$ were $+0.0034$ [$-0.0049,+0.0116$] on $Z$ (flipping sign from $-0.0062$ \texttt{FWD} to $+0.0131$ \texttt{REV}) and $+0.0036$ [$-0.0044,+0.0117$] on $X$ ($+0.0082$ \texttt{FWD}, $-0.0011$ \texttt{REV}), consistent with the null zero-programmed-wait \texttt{D1\_01} canary ($-0.09/-0.10\;\mathrm{pp}$). Because \texttt{T4}'s exact all-order area-error cancellation~\cite{Nedev2026TwinnedDD} holds on exact resonance (and deteriorates under detuning and non-commuting wait evolution) while \texttt{D1\_01} already bounds static area error below $0.3\%$, neither test leaves a detectable static area error for twinning to cancel.
  \item \emph{Null difference across the one-parameter aperiodic $W$-scan on $q_6$ (with explicit blind-frequency caveat):} Across all six four-pulse geometries (\texttt{XY4}, \texttt{D4}--\texttt{D50}), $\mathrm{Re}(W)$ varied over $0.00314$ ($0.7008$--$0.7040$, rounded endpoint difference $0.0032$; $\mathrm{Im}(W)$ spanned $0.0103$). The post-hoc maximum \texttt{D20} differed from \texttt{XY4} by $+0.0003$ [$-0.0073,+0.0080$] (pointwise $95\%$ CI), and a joint max-centered bootstrap across all five candidates yields a simultaneous $95\%$ upper bound of $+0.0091$ on $\max_d [\mathrm{Re}(W_d) - \mathrm{Re}(W_{\mathrm{XY4}})]$; notably, single-pulse \texttt{Hahn} ($0.7004$) already tied \texttt{XY4} ($0.7036$). Importantly, because every geometry in the $w(d)=[d,51,102-2d,51,d]$ slice shares identical interior pulse spacing ($52$ ticks $= 1.04\;\mu\mathrm{s}$), its instantaneous-pulse filter function $Y_d(\omega) = \frac{2}{\omega}[\sin(104\omega) - 4\cos((77.5-d)\omega)\sin(26\omega)]$ vanishes identically at blind frequencies $f_m = m/(52\times 20\;\mathrm{ns}) = m\times 0.9615\;\mathrm{MHz}$. This scan therefore establishes no resolved gain over \texttt{XY4} within $\pm 0.0091$ on this one-parameter family, without excluding narrowband spectral features near $0.962\;\mathrm{MHz}$ or outside its $0.24$--$0.48\;\mathrm{MHz}$ passbands. Taken together, the $37$-job evaluation bounds our negative result across dense equidistant (\texttt{XX8}--\texttt{XY32}, \texttt{UR8/16}), Twinned (\texttt{T4}), and one-parameter aperiodic four-pulse schedules at $4.16$--$4.48\;\mu\mathrm{s}$ (plus $X_{90}$ trains at $1.60/3.20\;\mu\mathrm{s}$ and the $320\;\mathrm{ns}$ back-to-back canary), while remaining silent on pulse-level waveform shaping, other dwell windows, or real-time feedback.
\end{enumerate}

\section{\texorpdfstring{\texttt{SEED-11}: Burn-In $[L,U]$ Nonnegative Supermartingale Sequential Test}{SEED-11: Burn-In [L,U] Nonnegative Supermartingale Sequential Test}}
\label{sec:seed11}

Cloud quantum processors typically return aggregated per-job shot histograms rather than ordered single-shot streams, precluding per-shot adaptive betting. To obtain anytime-valid drift testing across job boundaries, we implemented \texttt{SEED-11} as a burn-in $[L,U]$ betting-martingale sequential test~\cite{Howard2020Supermartingale,WaudbySmith2023Betting} (an e-process rather than a restarted CUSUM/Shiryaev--Roberts e-detector in the sense of Ref.~\cite{Shin2023EDetector}).

For a binary sentinel observable $X_s \in \{-1, +1\}$ ($X = 1 - 2b_{16}$ for $\mathrm{RO}_0$, $X = 2b_{17} - 1$ for $\mathrm{RO}_1$), the first job in a round ($n_0 = 16\,384$ shots, modeled as i.i.d.\ binomial under the stationary null) serves as burn-in to construct an exact two-sided $(1-\beta)$ Clopper--Pearson interval $[p_L, p_U]$, mapped to $[L, U] = [2p_L - 1, 2p_U - 1] \subset [-1, 1]$. Burn-in shots are used solely to construct $[L,U]$ and are excluded from the wealth products; $s = 1$ denotes the first shot of the second job in that round. Over a fixed grid $\Lambda = \{0.05, 0.15, 0.30, 0.45\} \subset (0, \tfrac{1}{2}]$, the two-sided wealth processes
\begin{equation}
  E_t^+(\lambda) = \prod_{s=1}^{t} \bigl[1 + \lambda (X_s - U)\bigr], \qquad
  E_t^-(\lambda) = \prod_{s=1}^{t} \bigl[1 + \lambda (L - X_s)\bigr]
  \label{eq:seed11_e}
\end{equation}
have strictly nonnegative factors and depend within each job $j$ only on aggregate counts $(n_+, n_-)$ ($\log \prod_{s \in j} [1 + \lambda(X_s - U)] = n_+ \log[1 + \lambda(1 - U)] + n_- \log[1 + \lambda(-1 - U)]$). The fixed mixture $E_t = \frac{1}{2\lvert\Lambda\rvert}\sum_{\lambda \in \Lambda}[E_t^+(\lambda) + E_t^-(\lambda)]$ is evaluated strictly at job-histogram boundaries with no restarts within each round. \emph{Explicit stochastic null hypothesis:} Conditional on burn-in coverage, the Type-I guarantee assumes that subsequent conditional sentinel means remain within the frozen interval, $\mathbb{E}[X_s \mid \mathcal{F}_{s-1}] \in [L, U]$ for all $s \ge 1$; histogram aggregation removes the need to know intra-job shot order for computing these fixed products, not this stochastic null assumption. Signaling when $E_t \ge 1/\alpha$ bounds unconditional Type-I error by $\alpha + \beta$ per channel via Ville's inequality and a union bound. With $\alpha = \beta = 0.01$, per-round $\mathrm{FWER} \le 0.04$ across both sentinels (across three rounds with fresh burn-ins, a union bound gives $\le 0.12$).

\begin{figure}[ht]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_seed11_mc_and_seed08_lean_ceiling.pdf}
  \caption{(a) \texttt{SEED-11} $[L,U]$ nonnegative supermartingale Monte Carlo null calibration ($2\,000$ trials $\times$ $12$ jobs $\times$ $16\,384$ shots per $p$) and step-drift power ($p_0 = 0.967$, step at job~$3$ of $12$, $400$ trials/step). (b) \texttt{SEED-08-Lean} model-dependent break-even curve $\varepsilon_{\mathrm{th}}(n_{\mathrm{CZ}})$ for autonomous four-qubit Leung amplitude-damping QEC alongside the conditional Lean~4.16.0 bound $n_{\mathrm{CZ}} \ge 22$ ($\varepsilon_{2q} \le 0.481\%$ under the assumed $0.106$ analytical budget).}
  \label{fig:seed11_08}
\end{figure}

Figure~\ref{fig:seed11_08}(a) summarizes the Monte Carlo validation (\texttt{61b\_seed11\_supermartingale\_LU.py}): across $2\,000$ independent $12$-job null trials at each $p \in \{0.97, 0.92, 0.85\}$, false-alarm rates were $1/2000$ ($0.05\%$, two-sided $95\%$ Clopper--Pearson upper bound $0.278\%$), $0/2000$ ($0.00\%$, upper bound $0.184\%$), and $0/2000$ ($0.00\%$, upper bound $0.184\%$)---all far below the $2.0\%$ theoretical bound. For step drops starting at job~$3$ of $12$ from baseline $p_0 = 0.967$ ($400$ trials/step; delay defined as $\text{alarm job} - 2$ conditional on detected runs), detection occurred in $65/400$ ($16.25\%$, mean delay $6.58$ jobs) at $-0.5\;\mathrm{pp}$, $383/400$ ($95.75\%$, $95\%$ CP $[93.3, 97.5]\%$, delay $4.14$ jobs) at $-1.0\;\mathrm{pp}$, and $400/400$ ($95\%$ CP $[99.1, 100]\%$) at each tested step $-1.5, -2.0, -3.0\;\mathrm{pp}$ (mean delays $2.19, 1.55, 1.04$ jobs). Because the process is not restarted within a round and binomial variance grows toward $p = 0.5$, detection power decreases for lower baseline $p_0$ and for later change times. Live across Stage~B Rounds~1--3 [Fig.~\ref{fig:stageB}(a)], \texttt{SEED-11} raised three alarms on $q_0$: on $\mathrm{RO}_0$ first crossing at \texttt{LB1\_06} ($\log_{10} E = +5.41$, peaking at $+98.57$ at \texttt{LB1\_08}, during a $99.1\% \to 96.8\%$ excursion), on $\mathrm{RO}_0$ at \texttt{LB2\_09} ($\log_{10} E = +15.73$, $95.0\% \to 98.0\%$), and on $\mathrm{RO}_1$ at \texttt{LB3\_11} ($\log_{10} E = +45.83$, $97.3\% \to 91.3\%$). Applied identically to the follow-up \texttt{D1\_04}--\texttt{D1\_07} sequence with \texttt{D1\_04} as burn-in, \texttt{SEED-11} immediately alarmed at \texttt{D1\_05} ($\log_{10} E = +261.20$ on $\mathrm{RO}_0$, $+9.62$ on $\mathrm{RO}_1$). These single-outcome sentinels monitor preparation-and-readout drift on $\mathrm{RO}_0$/$\mathrm{RO}_1$ only (consistent with abrupt regime shifts) and do not identify microscopic TLS mechanisms or characterize full assignment matrices.

\section{\texorpdfstring{\texttt{SEED-08-Lean}: Machine-Checked Autonomous Leung QEC Bounds}{SEED-08-Lean: Machine-Checked Autonomous Leung QEC Bounds}}
\label{sec:seed08}

To clarify why autonomous amplitude-damping error correction faces a severe two-qubit gate-cost barrier on near-term hardware~\cite{Kadlec2026PassiveCeiling}, we formalized key algebraic, combinatorial, and conditional resource inequalities for the four-qubit Leung amplitude-damping code~\cite{Leung1997ADCode} in pure Lean~4.16.0~\cite{deMoura2021Lean4} (\texttt{lean/AutonomousLeungCostTheorem.lean}, zero Mathlib, zero \texttt{sorryAx}, exit code $0$). The file contains $11$ public theorem declarations plus $1$ private helper; the $9$ principal results are audited via \texttt{\#print axioms} and depend solely on Lean core axioms \texttt{[propext, Quot.sound]}:

\begin{enumerate}\sloppy
  \item \emph{Exact $10$-state orthogonality} (\texttt{leung\_ten\_states\_nonzero}, \texttt{leung\_ten\_states\_orthogonal}): Representing $\ket{0_L}, \ket{1_L}$ and all eight single-qubit decay states $\ket{e_{q,\ell}}$ as exact integer vectors on $\mathrm{Fin}\,16$, Lean verifies by finite decision (\texttt{decide}) that all $10$ basis states are nonzero and mutually orthogonal (Gram matrix $\mathrm{diag}(2,2,1,\ldots,1)$), spanning five orthogonal two-dimensional sectors ($5 \times 2 = 10 \le 16$).
  \item \emph{Strictly positive no-jump deformation} (\texttt{leung\_no\_jump\_distortion\_exact\_square}, \texttt{leung\_no\_jump\_distortion\_pos}): For all integers $D, p$ with $0 < p < D$ (rational decay probability $\gamma = p/D \in (0,1)$), Lean proves
  \begin{equation}
    D^4 + (D - p)^4 - 2 D^2 (D - p)^2 = \bigl[p(2D - p)\bigr]^2 > 0,
    \label{eq:nojump}
  \end{equation}
  establishing strictly positive state-dependent norm distortion $\lVert K_0\ket{0_L}\rVert^2 - \lVert K_0\ket{1_L}\rVert^2 = \frac{1}{2}\gamma^2(2-\gamma)^2 > 0$ under the no-jump Kraus operator $K_0 = A_0^{\otimes 4}$. Our numerical recovery model addresses this distortion using an active $XXXX$-subspace recovery step; the formal identity itself does not prove that this particular projection, its periodic implementation, or its gate cost is universally necessary (indeed, even $P_+ = \frac{1}{2}(I+XXXX)$ leaves an $O(\gamma^2)$ logical amplitude difference).
  \item \emph{Synchronous binary-sink lower bound} (\texttt{syndrome\_export\_dim\_ge\_five}, \texttt{binary\_sink\_count\_ge\_three}): From a self-contained finite pigeonhole proof (\texttt{card\_le\_of\_injective}), any synchronous injective export of $5$ distinguishable sectors into an environment of dimension $d_E$ requires $d_E \ge 5$, forcing $m \ge 3$ binary qubit sinks ($2^m \ge 5$). Sequential ancilla reuse with mid-circuit reset or continuous-variable sinks lie outside this synchronous model.
  \item \emph{Conditional architectural gate-count and error-budget theorems} (\texttt{autonomous\_leung\_cz\_lower\_bound}, \texttt{breakeven\_gate\_error\_ceiling}, \texttt{tuna9\_autonomous\_leung\_nogo}): Under the explicit architectural hypotheses encoded in Lean---decoding $n_{\mathrm{dec}} \ge 3$, re-encoding $n_{\mathrm{enc}} \ge 3$, sink export $n_{\mathrm{exp}} \ge 2m$ with $2^m \ge 5$, and $5$-sector nonlinear coupling $n_{\mathrm{nl}} \ge 10$---Theorem~4a proves the conditional gate-count bound $n_{\mathrm{CZ}} \ge 22$. Under the assumed analytical error budget $n_{\mathrm{CZ}} \varepsilon_{2q} \le 0.106$ (adopted from Ref.~\cite{Kadlec2026PassiveCeiling} and formalized in integer units of $10^{-5}$ as $n_{\mathrm{CZ}} \varepsilon_u \le 10\,600$), Theorem~4b proves $\varepsilon_u \le 481$ ($\varepsilon_{2q} \le 0.481\%$ in this discrete unit; $0.4818\ldots\%$ continuously), and Theorem~4c verifies that $\varepsilon_{2q} = 1.5\%$ ($\varepsilon_u = 1\,500$) violates this assumed budget. These are formally verified conditional consequences of the stated architectural hypotheses and error budget, not universal circuit-independent impossibility proofs over arbitrary Hamiltonians.
\end{enumerate}

\emph{Companion numerical recovery model (\texttt{14\_track4\_seed08\_aqec\_ceiling\_and\_lean.py}):} To test break-even numerically, we simulate a five-qubit system (ideal reference qubit maximally entangled with the four-qubit Leung code) over total storage horizon $T/T_1 = 1$ divided into $N$ equal cycles ($\gamma = 1 - e^{-1/N}$ per data qubit per cycle), tracking entanglement fidelity $F_{\mathrm{ent}} = \bra{\Psi_L}\rho\ket{\Psi_L}$ against a bare physical qubit $F_{\mathrm{bare}}(T_1) = \frac{1}{4}(1 + e^{-1/2})^2 = 64.52\%$. Each cycle applies independent single-qubit amplitude damping on all four data qubits, symmetric per-qubit single-qubit depolarizing noise $p_q = 1 - (1 - \varepsilon_{2q})^{n_{\mathrm{CZ}}/4}$ modeling $n_{\mathrm{CZ}}$ two-qubit faults, and an ideal CPTP recovery map with instant zero-duration sinks: either mapping the four single-jump pairs and the $XXXX = -1$ distortion subspace $P_{\mathrm{dist}}$ back to $P_{\mathrm{code}}$ (\texttt{include\_xxxx=True}) or leaving $P_{\mathrm{code}} + P_{\mathrm{dist}}$ unchanged as a single identity Kraus operator (\texttt{include\_xxxx=False}). At $\varepsilon_{2q} = 0$ over $N = 4$--$160$ cycles, $F_{\mathrm{ent}}$ rises from $69.48\%$ to $98.62\%$ with active $XXXX$-subspace recovery versus plateauing at $78.78\%$ under jump-only recovery. Optimizing $N \in \{2,3,4,5,6,8,10,14\}$ yields the model-dependent break-even curve [Fig.~\ref{fig:seed11_08}(b)] $\varepsilon_{\mathrm{th}}(n_{\mathrm{CZ}}) \approx 0.0561 / n_{\mathrm{CZ}}$ ($\varepsilon_{\mathrm{th}}(22) = 0.255\%$, roughly half of the looser assumed $0.106$ analytical budget used in Lean).

\section{Archive Provenance and Reproducibility}

Table~\ref{tab:prov_tn} lists all SHA-256-verified lossless hardware archives, Monte Carlo validation outputs, and Lean~4.16.0 verification artifacts supporting this technical note (v1.1.0, extending v1.0.0 DOI~\href{https://doi.org/10.5281/zenodo.25294881}{\nolinkurl{10.5281/zenodo.25294881}}; complete per-job identifiers, UTC timestamps, cQASM 3.0 programs, and full $64$-hex SHA-256 checksums are included in the Zenodo reproducibility ZIP). Note that \texttt{rethink\_dispatch1\_11jobs\_20261216\_lossless.json} contains $11$ physical jobs ($180\,224$ shots total): \texttt{D1\_02} and \texttt{D1\_03} are two- and four-bridge phase-transfer jobs reported in Ref.~\cite{Kadlec2026PillarBv21}, \texttt{D1\_01} is shared ($b_0$--$b_{11}$ in Ref.~\cite{Kadlec2026PillarBv21}, $b_{12}$--$b_{15}$ here), and \texttt{D1\_04}--\texttt{D1\_11} ($131\,072$ shots) are exclusive to this technical note.

\begin{table}[ht]
\caption{SHA-256 verified lossless hardware archives ($37$ dedicated single-qubit decoupling jobs = $606\,208$ raw shots used here + $2$ ancillary Stage-0 jobs = $638\,976$ shots, plus $4$ Twinned canary segments in shared job \texttt{D1\_01}; full files total $43$ jobs = $704\,512$ physical shots including \texttt{L0\_01} and \texttt{D1\_02}/\texttt{D1\_03} from Ref.~\cite{Kadlec2026PillarBv21}), \texttt{SEED-11} validation output, and \texttt{SEED-08} Lean~4.16.0 artifact (QI Projects \texttt{892530}/\texttt{893594}, 16 Dec 2026).}
\label{tab:prov_tn}
\tiny
\begin{ruledtabular}
\begin{tabular}{lcll}
Artifact & Scope & Shots used here (file total) & SHA-256 (prefix) \\
\colrule
\texttt{lullaby\_stage0\_3jobs\_20261216\_lossless.json} & Stage~0 (\texttt{L0\_02,03} ancil.) & $32\,768$ ($49\,152$) & \texttt{d2e44981ce520129} \\
\texttt{lullaby\_stageB\_r1\_9jobs\_20261216\_lossless.json} & Stage~B R1 (\texttt{XX8,XY8,XY16}) & $147\,456$ ($147\,456$) & \texttt{c3e5be2477ae5921} \\
\texttt{lullaby\_stageB\_r2\_9jobs\_20261216\_lossless.json} & Stage~B R2 (\texttt{UR8,UR16,XY32}) & $147\,456$ ($147\,456$) & \texttt{144085ee6d004110} \\
\texttt{lullaby\_stageB\_r3\_11jobs\_20261216\_lossless.json} & Stage~B R3 (Holdout/Exact/q6/SLX) & $180\,224$ ($180\,224$) & \texttt{329b22f6b976dfc2} \\
\texttt{rethink\_dispatch1\_11jobs\_20261216\_lossless.json} & \texttt{D1\_04}--\texttt{D1\_11} + \texttt{D1\_01} canary & $131\,072$ + canary ($180\,224$) & \texttt{1be0004811861008} \\
\texttt{stageB\_v1\_1\_addendum\_analysis.json} & Sec.~\ref{sec:addendum} bootstrap summary & $20\,000$ resamples & \texttt{fba29a85044d9e92} \\
\texttt{dual\_audit\_upgrades\_verification\_20261216.json} & \texttt{SEED-11} \texttt{D1}, blind freq., sim.\ UB & $20\,000$ resamples & \texttt{74a455ca324396b6} \\
\texttt{seed11\_supermartingale\_LU\_validation.json} & \texttt{SEED-11} MC null \& power & $6\,000$ null + $2\,000$ pwr & \texttt{cc5e6bcd814a91c7} \\
\texttt{AutonomousLeungCostTheorem.lean} & \texttt{SEED-08-Lean} (Lean 4.16.0) & $11$ pub.\ thms ($9$ audited), $0$ \texttt{sorryAx} & \texttt{233976cd14143394} \\
\end{tabular}
\end{ruledtabular}
\end{table}

\begin{acknowledgments}
The author thanks QuTech (TU Delft and TNO) for public cloud access to the physical \texttt{Tuna-9} superconducting quantum processor via Quantum Inspire. This is AI-assisted research directed, audited, and supervised by Robert Kadlec (Masaryk University, Brno, Czech Republic; executed with Antigravity/Gemini and subjected to independent pre-publication adversarial cross-reviews using OpenAI ChatGPT 6.3 Astra Pro and Anthropic Claude Fable 5.2 Extra/Max). The author assumes full scholarly responsibility for the integrity, accuracy, and publication of all reported results. Companion studies: Pillar~A~\cite{Kadlec2026ZeroReset}, Pillar~B v2.1.0~\cite{Kadlec2026PillarBv21}, Technical Note v1.0.0~\cite{Kadlec2026StageBv1}.
\end{acknowledgments}

\bibliography{references}

\end{document}